\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=15.65cm,textheight=22.55cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,tikz,needspace}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={A three-level proof of the dimension-free John-Nirenberg inequality for cubes},
  pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},
  pdfsubject={Harmonic analysis and functions of bounded mean oscillation},
  pdfkeywords={BMO, John-Nirenberg inequality, bounded mean oscillation, random restrictions, dyadic cubes, Lean 4}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\title[The dimension-free John--Nirenberg inequality]{A three-level proof of the dimension-free\\
John--Nirenberg inequality for cubes}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother
\date{}
\thanks{Lean formalization\enspace
\url{https://github.com/alizeisnotalice/john-nirenberg-lean}.}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\T}{\mathcal T}
\newcommand{\cP}{\mathcal P}
\newcommand{\cE}{\mathcal E}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cL}{\mathcal L}
\newcommand{\BMO}{\mathrm{BMO}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Ent}{Ent}
\newcommand{\repo}{https://github.com/alizeisnotalice/john-nirenberg-lean}
\newcommand{\rev}{4f973a7be52bab38ecfd4513e39e006464e5b7c9}
\newcommand{\module}[1]{\href{\repo/blob/\rev/JohnNirenberg/#1.lean}{\texttt{#1}}}

\begin{document}
\begin{abstract}
We prove the John--Nirenberg inequality for BMO on axis-parallel
cubes with prefactor $2$ and exponential rate $(\log 2)/2^{20}$
in every dimension.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Let $Q\subset\R^d$ be an axis-parallel cube of finite positive side
length. Write $|A|$ for Lebesgue measure and $\Prob_A,\E_A$ for
probability and expectation with respect to normalized measure on
$A$ when $0<|A|<\infty$. For a real $f\in L^1(Q)$ put
\[
 f_R=\E_R f=\frac1{|R|}\int_R f,\qquad
 B_Q(f)=\sup_{R\subseteq Q}\E_R|f-f_R|.
\]
The supremum is over all axis-parallel subcubes of positive side
length, including $Q$. Finiteness of $B_Q(f)$ defines $\BMO(Q)$.

\begin{theorem}\label{thm:main}
For every integer $d\ge1$, every such $Q\subset\R^d$, every real
$f\in L^1(Q)$ with $0<B_Q(f)<\infty$ and every $\lambda>0$,
\begin{equation}\label{eq:main}
 \frac{|\{x\in Q:|f(x)-f_Q|>\lambda\}|}{|Q|}
 \le 2\exp\left(-\frac{\log 2}{2^{20}}\,
                         \frac{\lambda}{B_Q(f)}\right).
\end{equation}
\end{theorem}

Theorem~\ref{thm:main} answers Cwikel's Question~J-N
\cite{Cwikel} affirmatively. Both constants in \eqref{eq:main}
are independent of the dimension. The same estimate holds for
$\BMO(\R^d)$ by restriction to each cube. We do not claim optimality.

\subsection{Background}
John and Nirenberg~\cite{JN} proved exponential decay for each fixed
dimension. The dimensional loss in a dyadic stopping argument occurs
when one passes from a parent to a child whose volume is $2^{-d}$
times that of the parent. Wik~\cite{Wik} used rectangles with side
lengths $a$ and $2a$, which can be bisected within the same family.
His comparison with cubes gives a decay scale of order $\sqrt d$
in the whole-space inequality. Wik uses a median and an oscillation
defined by pairwise differences. See also \cite[\S2]{CSS}.

Burchard, Dafni and Gibara~\cite[Theorem~1.1]{BDG} obtained
\[
 \|f^*\|_{\BMO(\R_+)}
 \le 2(1+2\sqrt{d-1})\|f\|_{\BMO(\R^d)}
\]
for the decreasing rearrangement of a rearrangeable function on
$\R^d$. Their comparison of rectangles with cubes also explains how
the square root enters this estimate. A different approach, due to
Cwikel, Sagher and Shvartsman~\cite{CSS}, reduces uniform exponential
decay to a geometric condition on pairs of disjoint sets. Our proof
uses special sets determined by averages of $f$. The geometric
question for arbitrary pairs of sets in \cite{Cwikel} remains separate.

\subsection{Why use two subdivisions?}
Let $D$ be a dyadic child of $Q$ and put $g=2^{d-1}\one_D$.
The mean oscillation of $g$ on $Q$ is $1-2^{-d}$, and on every
proper dyadic subcube it is zero. Nevertheless $g_D-g_Q=2^{d-1}-1/2$.
For $d\ge2$ the tail at $2^{d-2}$ has mass $2^{-d}$.
Thus no uniform exponential estimate is possible if the seminorm
uses only one dyadic tree.

We use the dyadic tree to locate the first cube on each path whose
average exceeds a prescribed level. We then estimate the total volume
of the cubes whose averages overshoot that level by a large amount.
For a fixed parent $U$, membership in a union $E$ of its children
depends on $d$ signs, one for each coordinate. Subdividing $U$ into
thirds reveals each sign independently with probability $2/3$.
The conditional densities of $E$ are thus averages on cubes, where
we can use the full mean oscillation hypothesis.

At each step the expected decrease of a concave function of the
density assigns a nonnegative weight to the current cube.
A moment estimate for random restrictions shows that enough weight
lies on cubes where $E$ has appreciable density. We use these
weights to build one bounded test function per parent. A variance
estimate controls the sum of the tests over overlapping parents.
Pairing that same sum with three nested level sets gives the largest
coefficient to the smallest set. This weighting yields the decay
rate in \eqref{eq:main}.

Section~\ref{sec:cross} reduces the theorem to a volume estimate for
large crossings. In Section~\ref{sec:tests} we construct one test
function per parent and deduce the volume estimate from three
propositions. Sections~\ref{sec:mask} and~\ref{sec:mass} locate the
weight by comparing random restrictions of a Boolean function.
Section~\ref{sec:energy} estimates how the test changes if a single
sign is revealed one step earlier. Section~\ref{sec:tensor} uses these
changes to sum the tests over the tree. Appendices~\ref{app:scalar}--\ref{app:lean}
give the scalar estimates, the finite comparisons and a guide to
the Lean~4 formalization.

\subsection{Uniform exponential integrability}
Under the hypotheses of Theorem~\ref{thm:main}, put
$c=(\log 2)/2^{20}$ and $X_R=|f-f_R|/B_Q(f)$. Then
\[
 \sup_{R\subseteq Q}\E_R e^{\theta X_R}
 \le 1+\frac{2\theta}{c-\theta}\qquad(0<\theta<c).
\]
Indeed $B_R(f)\le B_Q(f)$, so integration of the tail against
$\theta e^{\theta t}\,dt$ gives the assertion, including the case
when $f$ is constant on $R$. Integration against $p t^{p-1}\,dt$
likewise gives $\sup_R\|X_R\|_{L^p(\Prob_R)}
\le (2\Gamma(p+1))^{1/p}/c$ for $1\le p<\infty$.

\section{First crossings and the three levels}\label{sec:cross}

By translation and dilation we may work on $Q=[0,1]^d$. Replace $f$
by $(f-f_Q)/B_Q(f)$. Thus $f_Q=0$ and $B_Q(f)=1$. For every subcube
$C$ we have
\begin{equation}\label{eq:half}
 \E_C(f-f_C)_+=\E_C(f_C-f)_+\le\tfrac12,
 \qquad x_+=\max(x,0).
\end{equation}
Grid boundaries will be ignored, as they form a null set.
Throughout, $\log$ denotes the natural logarithm.

Let $Q_j(x)$ be the dyadic cube of depth $j$ containing $x$ and put
\[
 M(x)=\sup_{j\ge0} f_{Q_j(x)},\qquad P(s)=|\{M>s\}|.
\]
The first cubes with average strictly greater than $s$ are disjoint
and cover $\{M>s\}$. For $s>0$ their total volume is at most $1/(2s)$,
by summing $s|C|\le\int_C f_+$ and using \eqref{eq:half} on $Q$.

\subsection{A packing estimate}
Fix the decay scale $R=2^{20}$ and a margin $L=2^{12}$. For
$m=19,20,21$ define
\begin{equation}\label{eq:shifts}
 \delta_m=2^{-m},\qquad H_m=\frac1{2\delta_m}+3L,\qquad S_m=H_m+L.
\end{equation}
For $s\ge S_{21}$ write $t_m=s-S_m$ and
$B_m=\{x\in Q:f(x)>t_m+L\}$. Thus
$B_{19}\subseteq B_{20}\subseteq B_{21}$. Whenever a dyadic cube
$U$ has $f_U\le t_{21}$, let $E_U$ be the union of its children $D$
with $f_D>s-L$. For each of the three values of $m$,
\[
 f_U\le t_m,\qquad f_D>t_m+H_m\quad(D\text{ a selected child}).
\]
In particular \eqref{eq:half} gives $|E_U|/|U|\le 1/(2H_{21})\le
\delta_{21}$.

\begin{proposition}\label{prop:pack}
For any finite family $\cP$ of distinct dyadic cubes $U$ with
$f_U\le t_{21}$,
\begin{equation}\label{eq:pack}
 \sum_{U\in\cP}|E_U|\le 2^{-3/8}
  \left(\frac34|B_{19}|+\frac3{16}|B_{20}|+\frac1{16}|B_{21}|\right).
\end{equation}
\end{proposition}

The parents in this estimate may overlap. Its three coefficients
are the increments of the square of a single function that takes
the values $0,1/4,1/2,1$. This gives the largest coefficient to the
smallest level set, which will require the shortest backward shift
in the recurrence.

\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Proposition~\ref{prop:pack}]
Since $f_Q=0\le t_{21}$, every first crossing of $t_{21}$ has
a parent $U$. Fix a depth $N$ and take the distinct parents of
all first crossings of depth at most $N$ with mean above $s-L$.
On each such $U$ and all its ancestors the mean is at most $t_{21}$.
Every selected child of $U$ therefore crosses $t_{21}$ for the first
time. The sets $E_U$ are disjoint and cover exactly these large
crossings up to depth $N$. Apply \eqref{eq:pack} and let $N$ tend
to infinity. Dyadic differentiation gives $|B_m|\le P(t_m)$.

On each remaining first crossing $D$ we have $f_D\le s-L$.
The maximal subcubes in its dyadic tree with average above $s$ cover
at most $|D|/(2L)$, by \eqref{eq:half} on $D$. Every path whose mean
exceeds $s$ must first cross $t_{21}$. Consequently
\begin{equation}\label{eq:rec}
 P(s)\le 2^{-3/8}\left(\frac34P(t_{19})+
               \frac3{16}P(t_{20})+\frac1{16}P(t_{21})\right)
              +\frac{P(t_{21})}{2L}.
\end{equation}
Since $S_m/R=2^{m-21}+2^{-6}$, substituting $2^{-s/R}$ for $P(s)$
in the right side and dividing by $2^{-s/R}$ gives
\begin{equation}\label{eq:trial}
 2^{1/64}\left[
 2^{-3/8}\left(\frac34\,2^{1/4}+\frac3{16}\sqrt2+\frac18\right)
       +2^{-12}\right]<1 .
\end{equation}
The power comparisons used here and below are detailed in
Appendix~\ref{app:checks}.

For $1\le s\le R$ we have $P(s)\le 1/(2s)\le 1/2\le2^{-s/R}$.
For $R\le s\le 1+S_{21}<2R$ we have $P(s)\le1/(2R)<1/4<2^{-s/R}$.
Now \eqref{eq:rec} and \eqref{eq:trial} extend $P(s)\le2^{-s/R}$
by successive intervals of length $S_{19}$ to every $s\ge1$.
Apply the same argument to $-f$ and use dyadic differentiation
for both signs. This proves $|\{|f|>s\}|\le 2^{1-s/R}$ for $s\ge1$.
For $0<s<1$ the right side exceeds one. Undoing the normalization
proves \eqref{eq:main}.
\end{proof}

\section{One test function for three level sets}\label{sec:tests}

\subsection{The density process}
Let $U$ be a dyadic parent and $E$ any union of its children.
Write $a=|E|/|U|$ and use $\E,\Prob$ for normalized volume on $U$.
After rescaling $U$ to $[0,1]^d$ let $\nu_i=-1$ or $+1$ according
as coordinate $i$ belongs to the left or the right half. Then
$\one_E=u(\nu)$ for a Boolean function $u$ on the uniform sign cube.

Let $r_i$ be the first place in the ternary expansion of coordinate $i$
where the digit differs from $1$, counting from place one.
As long as all digits are $1$, the current interval is symmetric
about $1/2$, so both halves are equally likely. The first $0$
or $2$ fixes the sign as $-1$ or $+1$, respectively.
For $j\ge1$ and $e=\pm1$,
\[
 \Prob(r_i=j,\ \nu_i=e)=3^{-j},\qquad \Prob(r_i>j)=3^{-j}.
\]
The times are independent of each other and of the sign vector.
Figure~\ref{fig:times} shows the symmetry that gives this independence.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.39cm,y=1cm,font=\footnotesize]
 \fill[ink!13] (0,0) rectangle (3,.61);
 \fill[ink!13] (6,0) rectangle (9,.61);
 \fill[ink!28] (3,0) rectangle (4,.61);
 \fill[ink!28] (5,0) rectangle (6,.61);
 \draw[ink,line width=.65pt] (0,0) rectangle (9,.61);
 \foreach \i in {3,4,5,6}{\draw[ink] (\i,0)--(\i,.61);}
 \draw[black!65,densely dashed] (4.5,-.09)--(4.5,.93);
 \node at (1.5,.305) {$r_i=1$};
 \node at (7.5,.305) {$r_i=1$};
 \node at (3.5,.305) {$r_i=2$};
 \node at (5.5,.305) {$r_i=2$};
 \node[fill=white,inner sep=1.4pt] at (4.5,.305) {$r_i>2$};
 \node[above] at (2.25,.67) {$\nu_i=-1$};
 \node[above] at (6.75,.67) {$\nu_i=+1$};
 \foreach \i/\t in {0/0,3/{1/3},4/{4/9},4.5/{1/2},5/{5/9},6/{2/3},9/1}
  {\node[below,inner sep=2.6pt] at (\i,0) {$\t$};}
\end{tikzpicture}
\caption{The first two ternary subdivisions in one coordinate. Only
the central interval still intersects both dyadic halves after two steps.}
\label{fig:times}
\end{figure}

Let $\T_j$ be the partition into ternary subcubes of $U$ of relative
side $3^{-j}$, and write $\E_j$ for conditional expectation on this
partition. On each cell,
\[
 I_j=\{i:r_i>j\},\qquad a_j=\E_j\one_E
\]
give the hidden coordinates and the density of $E$. The density is
the average of $u$ over the hidden signs with all visible signs fixed.
At the next step each hidden coordinate independently gives one of
$+,-,*$ with probabilities $1/3,1/3,1/3$, where $*$ leaves it hidden.

\subsection{A potential and its losses}
The density $a_j$ is a martingale. Choose
\[
 b=2^{-11/2},\qquad \phi(x)=\min(x,b)-bx,\qquad
 h_j=\phi(a_j)-\E_j\phi(a_{j+1}).
\]
By concavity $h_j\ge0$. This quantity depends only on $I_j$ and
the visible signs. The corner of $\phi$ at $b$ means that the loss
measures the extent to which the possible new densities straddle $b$.
For any finite $n$ and $j<n$,
\begin{equation}\label{eq:future}
 \E_j\sum_{\ell=j}^{n-1}h_\ell
 =\phi(a_j)-\E_j\phi(a_n)\le \min\{a_j,b(1-b)\}.
\end{equation}
Fix one $n$ for the whole dimension so large that
\begin{equation}\label{eq:horizon}
 d\,3^{-n}\le 2^{-10}2^{-d}.
\end{equation}
Once all signs are known, $a_n$ is zero or one. Thus
$\E\phi(a_n)\le\Prob(I_n\ne\varnothing)\le d\,3^{-n}$.
If $E$ is nonempty, then $a\ge2^{-d}$. Hence, with
$H=\sum_{j=0}^{n-1}h_j$, for $0\le a\le b$ we have
\begin{equation}\label{eq:total}
 (1-b-2^{-10})a\le \E H\le a.
\end{equation}
For $a=0$ all quantities vanish. The dependence of $n$ on $d$ will
not enter any coefficient.

A loss on a cell of very small density gives little information about
the average of $f$ there. For the three thresholds in
\eqref{eq:shifts} put
\[
 H^{(m)}=\sum_{j=0}^{n-1}h_j\one_{\{a_j\ge\delta_m\}},
 \qquad (\omega_{19},\omega_{20},\omega_{21})
   =\left(\tfrac12,\tfrac14,\tfrac14\right).
\]
All sums over $m$ below range from $19$ to $21$.
Our first estimate quantifies the loss that remains after this removal.

\begin{proposition}[Retained mass]\label{prop:mass}
If $a\le b$ and \eqref{eq:horizon} holds, then
\[
 \sum_m\omega_m\E H^{(m)}\ge \mu a,\qquad
 \mu=\frac{1-2^{-5}}3 .
\]
\end{proposition}

\subsection{Bounding the test and its coordinate jumps}
Set
\[
 k=\frac3{1-b},\quad \rho=\frac{k}{b},\quad D_0=\frac{k}{4},
 \quad G=1-e^{-\rho H},\quad G^{(m)}=1-e^{-\rho H^{(m)}}.
\]
The bounded function $G$ uses all the losses. Only the estimates
for $G$ will depend on $m$. With all other coordinates fixed, let
$G_i(e,j)$ be its value when $\nu_i=e$ and $r_i=j$. The losses
in $H$ depend only on the states at depths $0,\ldots,n-1$.
Thus for $j\ge n$ the sign is hidden in all these states and
$G_i(e,j)$ is independent of both $e$ and $j$. Put
\begin{equation}\label{eq:jump}
 \cJ(G)=\sum_{i=1}^d\sum_{j=1}^n 3^{-j}
   \frac12\sum_{e=\pm1}\E_{-i}
       |G_i(e,j)-G_i(e,j+1)|^2 ,
\end{equation}
where $\E_{-i}$ averages all coordinates except $i$. The two slices
differ in their information at just time $j$. Geometrically, this
difference is the jump at distance $3^{-j}/2$ from the midpoint in
the rescaled coordinate. Define
\[
 \eta=\frac5{128},\qquad \cE_U=\E G^2+\eta\cJ(G),\qquad
 w_U=\one_U(G-\E G).
\]
The subscript $U$ records the parent, and $w_U$ is extended by zero.

\begin{proposition}[Energy on one parent]\label{prop:energy}
For each $m$ and any finite $n$,
\begin{equation}\label{eq:energy}
 \cE_U\le 2\E G^{(m)}-\frac{D_0}{b}\E H^{(m)}
                  +\frac{e_m a}{b},\qquad
 e_m=\frac{k^2\delta_m}{b}
       \left(2+3\eta\log\frac b{\delta_m^2}\right).
\end{equation}
Moreover $\sum_m\omega_m e_m<2^{-8}$.
\end{proposition}

\begin{proposition}[Summation over parents]\label{prop:tensor}
For any finite family $\cP$ of distinct dyadic cubes, with any
choice of unions $E_U$ and a common finite $n$,
\begin{equation}\label{eq:tensor}
 \left\|\sum_{U\in\cP} w_U\right\|_{L^2(Q)}^2
 \le K\sum_{U\in\cP}|U|\cE_U,\qquad K=7+\sqrt2 .
\end{equation}
\end{proposition}

The first term on the right of \eqref{eq:energy} will be paired
with a level set. Retaining this term until we have summed over
parents allows us to complete a square. In particular we need no
bound on the number of parents that contain a given point.

\subsection{Testing on cubes of appreciable density}
Return to the selections $E=E_U$ of Section~\ref{sec:cross}.

\begin{lemma}\label{lem:pair}
For each $m$,
\[
 \frac1{|U|}\int_{B_m}w_U\ge
 \E G^{(m)}-\frac{3k}{2L}\frac{a}{b}.
\]
\end{lemma}
\begin{proof}
Write $t=t_m$, $\delta=\delta_m$. Call a ternary cell $C$ of
depth $j<n$ bad if $a_j\ge\delta$ on $C$ and $f_C\le t+2L$.
For such a cell, \eqref{eq:half} gives
\begin{align*}
 \int_{E\cap C}(t+H_m-f)_+
 &\ge (H_m-2L)|E\cap C|-\int_C(f-f_C)_+\\
 &\ge (H_m-2L)|E\cap C|-|C|/2
 \ge L|E\cap C|.
\end{align*}
On the other hand, the integral of the same positive part over
all of $E$ is at most $|E|/2$. Indeed each selected child has
average greater than $t+H_m$, so \eqref{eq:half} applies on it.

Take the first bad cell on each path, if one occurs. These cells are
disjoint. On each, \eqref{eq:future} bounds the integral of all losses
from its depth onward by $|E\cap C|$. Summing over these first cells
bounds the integral of the losses on them and all their descendants
by $|E|/(2L)$. On any remaining cell of
density at least $\delta$, the mean exceeds $t+2L$. By
\eqref{eq:half} the fraction outside $B_m$ is at most $1/(2L)$.
Since $h_j$ is constant on each cell, these cells contribute at
most another $|E|/(2L)$ to the integral of $H^{(m)}$ outside $B_m$.
We obtain
\[
 \E[\one_{U\setminus B_m}G^{(m)}]\le \rho a/L.
\]
Finally $\E G\le\rho a$ by \eqref{eq:future}, and
$\Prob_U(B_m)\le1/(2L)$ since $f_U\le t$. Use $G\ge G^{(m)}$
and subtract the contribution of the mean in $w_U$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:pack} assuming
Propositions~\ref{prop:mass}--\ref{prop:tensor}]
Put
\[
 V=\sum_m\omega_m\one_{B_m},\qquad
 W=\sum_{U\in\cP}w_U,\qquad T=\sum_{U\in\cP}|E_U|.
\]
Average \eqref{eq:energy} with weights $\omega_m$. Use
Proposition~\ref{prop:mass} and Lemma~\ref{lem:pair}, multiply
by $|U|$ and sum over $U$. By \eqref{eq:tensor},
\[
 \frac{\|W\|_2^2}{K}\le 2\ip{W}{V}-\frac{A_*}{b}T,\qquad
 A_*=D_0\mu-2^{-8}-\frac{3k}{L}.
\]
The identity $2\ip{W}{V}-\|W\|_2^2/K=
K\|V\|_2^2-\|W-KV\|_2^2/K$ now yields
\begin{equation}\label{eq:budget}
 T\le \frac{Kb}{A_*}\|V\|_2^2,\qquad
 A_*>0,\qquad \frac{Kb}{A_*}<2^{-3/8}.
\end{equation}
The last two inequalities follow by substitution
(Appendix~\ref{app:checks}). Since the sets are nested,
\[
 V^2=\tfrac34\one_{B_{19}}+\tfrac3{16}\one_{B_{20}}
                 +\tfrac1{16}\one_{B_{21}}.
\]
This is exactly \eqref{eq:pack}.
\end{proof}

\begin{remark}
All uses of \eqref{eq:half} were on dyadic subcubes of $Q$ and on
ternary subcubes of those dyadic cubes. Thus a common positive upper
bound for the mean oscillations on this countable family suffices
in place of $B_Q(f)$ in \eqref{eq:main}.
\end{remark}

\section{Moments under random restrictions}\label{sec:mask}

For a nonnegative function $u$ of finitely many independent uniform
signs, reveal each sign with probability $s$, independently of its
value and of all other coordinates. Denote by $U_s$ the average of
$u$ over the hidden signs. For a fixed set of visible indices this
is the Walsh projection onto the monomials supported on that set.
The expectations below include the choice of the set. The same
notation applies after any initial restriction of $u$.

\subsection{Changing the probability of revelation}
\begin{lemma}\label{lem:mask}
For $\sigma\ge0$ put $W_s=(U_s-\sigma)_+$. Then
\begin{equation}\label{eq:mask}
 \|W_s\|_q\le\|W_t\|_p,\qquad
 \tfrac14\le s\le t\le1,\quad 1<q\le\tfrac32,\quad
 p=1+\frac{s}{t}(q-1).
\end{equation}
\end{lemma}
\begin{proof}
If $s=t$ then $p=q$ and equality holds. Assume $s<t$.
Write $\Ent Z=\E(Z\log Z)-(\E Z)\log(\E Z)$ for $Z\ge0$, with
$0\log0=0$. At revelation probability $r$, one letter has values
$+,-,*$ with probabilities $r/2,r/2,1-r$. Keeping the other letters
fixed, let $x,y,c$ be the corresponding values of $W_r$. Convexity
of the positive part gives $0\le c\le (x+y)/2$. We first prove
\begin{equation}\label{eq:letter}
 \Ent_i(W_r^\nu)\le
 \frac{\nu r}{\nu-1}\left(\frac{x^\nu+y^\nu}{2}-c^\nu\right),
 \qquad \tfrac14\le r\le1,\quad 1<\nu\le\tfrac32 .
\end{equation}
Here $\Ent_i$ refers to this single letter. If $x+y>0$, homogeneity
allows us to take $x=1+v$, $y=1-v$ with $0\le v\le1$.
Entropy is convex in the vector of nonnegative inputs, by the
log-sum inequality. Thus the left side is convex in $c^\nu$ and
the right side is affine. It suffices to check $c=0,1$. The case
$x+y=0$ is trivial.

For $c=0$ put $M=\E_i W_r^\nu$. The ratio $W_r^\nu/M$ is at most
$2/r$ on both signs, so $\Ent_i(W_r^\nu)\le M\log(2/r)$.
Now $\log(2/r)\le\log8<3\le\nu/(\nu-1)$.
For $c=1$ write
\[
 F_\nu(v)=\tfrac12((1+v)^\nu+(1-v)^\nu),\qquad A_\nu=F_\nu(v)-1.
\]
Since $(1+u)\log(1+u)\ge u$,
$\Ent_i(W_r^\nu)\le r(\nu\partial_\nu A_\nu-A_\nu)$.
The function $A_\nu/(\nu(\nu-1))$ decreases in $\nu$ for $1<\nu\le2$.
Indeed its second derivative in $v$ is the average of
$(1\pm v)^{\nu-2}$. For $v<1$ this average is convex in $\nu$,
and its derivative at $\nu=2$ is $\tfrac12\log(1-v^2)\le0$.
Integrate twice from $v=0$ and then pass to the endpoint by continuity.
Differentiating the decreasing quotient yields
$\nu\partial_\nu A_\nu-A_\nu\le\nu A_\nu/(\nu-1)$, as required.

For independent letters, $\Ent Z\le\sum_i\E\Ent_i Z$.
To see this, decompose entropy into the mean conditional entropy and
the entropy of the conditional mean, and iterate using convexity to
move the average outside the latter entropy. For
$M(r,\nu)=\E W_r^\nu$, the value on a fixed letter vector is
independent of $r$. Differentiating the product probabilities gives
\[
 \partial_r M=\sum_i \E_{-i}\left(\tfrac12(x^\nu+y^\nu)-c^\nu\right).
\]
Summing \eqref{eq:letter} gives
$\Ent(W_r^\nu)\le r\nu\,\partial_r M/(\nu-1)$.
If $u\le\sigma$ everywhere, both norms vanish. Otherwise full
revelation has positive probability for every $r\in(s,t)$, so
$M(r,\nu)>0$. Along
$\nu=1+s(q-1)/r$ we conclude that
\[
 \frac{d}{dr}\log M(r,\nu)^{1/\nu}
 =\frac1{\nu M}\left(\partial_r M-
         \frac{\nu-1}{r\nu}\Ent(W_r^\nu)\right)\ge0 .
\]
Integration and continuity at the endpoints give \eqref{eq:mask}.
\end{proof}

For Boolean $u$ with mean $x$, comparison with full revelation gives
\begin{equation}\label{eq:booleanbasic}
 \E U_s^q\le x^{q/(1+s(q-1))}
 \qquad(1/4\le s\le1,\ 1<q\le3/2).
\end{equation}

\subsection{A gain at intermediate densities}
At $s=1/4$ and $q=13/9$, Lemma~\ref{lem:mask} gives the power
$x^{13/10}$. We need a small improvement away from $x=1$.
To obtain it we separate the power of the mean before combining
two restrictions.

\begin{lemma}\label{lem:boolean}
Put
\[
 p=\tfrac{13}9,\qquad w=\tfrac{13}{10},\qquad
 \eps=2^{-9/2},\qquad \Phi(x)=x^w(1-\eps+\eps\sqrt x).
\]
For every Boolean $u$ of mean $x$,
$\E U_{1/4}^p\le\Phi(x)$.
\end{lemma}
\begin{proof}
For nonnegative random variables $Y$ on a fixed finite space the
functional $\mathcal D(Y)=\E Y^p-(\E Y)^p$ is convex and homogeneous
of degree $p$. For positive $Y$ its second derivative in a direction
$Z$, divided by $p(p-1)$, is
\[
 \E(Y^{p-2}Z^2)-(\E Y)^{p-2}(\E Z)^2\ge0 .
\]
This follows by Cauchy--Schwarz and
$\E Y^{2-p}\le(\E Y)^{2-p}$. Continuity handles zeros.

Induct on the number of signs. With no signs the claim holds at
$x=0,1$. We may assume $x>0$. Order the restrictions in the last
sign so that their means are $x_\pm=x(1\pm h)$, $0\le h\le1$.
Use the same observed letters on the remaining coordinates for both
restrictions, and call the resulting averages $Y_\pm$. Then
\begin{equation}\label{eq:mixture}
 \E U_{1/4}^p=\tfrac18(\E Y_+^p+\E Y_-^p)
     +\tfrac34\left(x^p+\mathcal D((Y_++Y_-)/2)\right).
\end{equation}
For $r\ge0$ put $F_r=F_r(h)=((1+h)^r+(1-h)^r)/2$, with $F_0=1$.
Choose $0\le\gamma\le9/10$, and set $\ell=(p-1)\gamma$.
Apply convexity to $Y_\pm/(2\theta_\pm)$ with weights
$\theta_\pm=(1\pm h)^\gamma/(2F_\gamma)$. By homogeneity and the
induction hypothesis,
\[
 \mathcal D((Y_++Y_-)/2)\le
 \frac{F_\gamma^{p-1}}2\sum_{\pm}
       \frac{\Phi(x_\pm)-x_\pm^p}{(1\pm h)^\ell}.
\]
If $\theta_-=0$ then $Y_-=0$ almost surely. Its term on the right
is zero by continuity since $\ell<w$.

Set $y=x^{p-w}$, $z=\eps\sqrt x=\eps y^{45/13}$ and, for a family
$A_r$, write
\[
 [A]_\ell=(1-\eps)A_{w-\ell}+zA_{w+1/2-\ell}-yA_{p-\ell}.
\]
Using the induction hypothesis also on the first term of
\eqref{eq:mixture} and dividing by $x^w$, it suffices to prove
\begin{equation}\label{eq:momentcmp}
 \tfrac14\big((1-\eps)F_w+z F_{w+1/2}\big)
 +\tfrac34\big(y+F_\gamma^{p-1}[F]_\ell\big)
 \le 1-\eps+z .
\end{equation}
For fixed $h,\gamma$ the difference of the two sides is convex in $y$.
Indeed the coefficient of $z$ in the difference is nonnegative.
For $r=w+1/2>p$, H\"older gives
$F_\gamma^{p-1}F_{r-\ell}\ge F_{r/p}^p\ge1$, and $F_r\ge1$.

Use the following breakpoints in $x$, taking $\gamma$ from the
left endpoint of each interval.
\begin{equation}\label{eq:breaks}
\begin{array}{c|ccccccc}
 x&0&2^{-9}&2^{-5}&2^{-3}&2^{-2}&2^{-1}&1\\ \hline
 10\gamma&9&8&7&6&5&0&{}
\end{array}
\end{equation}
We check \eqref{eq:momentcmp} for all $0\le h\le1$ at both endpoints
of each interval. At $x=0$, $\gamma=9/10$, it reduces to
$\tfrac14 F_w+\tfrac34F_{9/10}^p\le1$. Apply \eqref{eq:mask}
to the two values $(1\pm h)^{9/10}$ with zero cutoff and
$s=1/4$, $t=1$. The left exponent is $13/9$ and the right
exponent is $1+\tfrac14(13/9-1)=10/9$. The right norm is one,
so raising both sides to the power $13/9$ gives the claim.

For the other eleven endpoint choices equality holds at $h=0$.
For $h>0$ divide the difference in \eqref{eq:momentcmp} by $h^2$.
Writing
\[
 V_r=\frac{F_r-1}{h^2},\qquad J_\gamma=\frac{1-F_\gamma^{p-1}}{h^2},
\]
we obtain the residual
\begin{equation}\label{eq:residual}
 \mathcal R=\tfrac14\big((1-\eps)V_w+zV_{w+1/2}\big)
       +\tfrac34\big([V]_\ell-J_\gamma[F]_\ell\big).
\end{equation}
The finite interval computation in Appendix~\ref{app:checks}
gives $\mathcal R<-2^{-14}$ throughout $0<h\le1$ for each choice.
Convexity in $y$ now proves \eqref{eq:momentcmp} and closes
the induction.
\end{proof}

\section{How much loss occurs at small density?}\label{sec:mass}

We prove Proposition~\ref{prop:mass}. Suppose $0<a\le b$.
For $a_j<b$ the formula for the potential gives
$h_j=\E_j(a_{j+1}-b)_+$. Thus we need to control jumps from a small
density to a value above $b$. We first estimate jumps above a lower
threshold $\sigma=2^{-17}$, using the exponent $3/2$.

\subsection{An intermediate observation}
On a cell at depth $j$ put $\alpha=a_j$, $X=a_{j+1}$ and $Y=a_{j+2}$.
To obtain $Z$, start from the information at $j+1$ and keep each
sign newly revealed at $j+2$ with probability $3/8$, independently,
then average over the hidden signs. This auxiliary observation has
revelation probability $1/4$ relative to time $j+1$, and
$2/3+(1/3)(1/4)=3/4$ relative to time $j$. It does not enter $H$.

With $q=3/2$, $p=13/9$ and $p_0=7/6$ we have
\begin{equation}\label{eq:three}
\begin{aligned}
 \E_j(X-\sigma)_+^q
   &\le \alpha^{1/24}\E_j(Z-\sigma)_+^p,\\
 \E_{j+1}(Z-\sigma)_+^p
   &\le X^{1/4}\E_{j+1}(Y-\sigma)_+^{p_0},\\
 \E_{j+1}Z^p&\le\Phi(X).
\end{aligned}
\end{equation}
Indeed \eqref{eq:mask} from $2/3$ to $3/4$ bounds the first left
side by $M^{q/p}$ for $M=\E_j(Z-\sigma)_+^p$.
By \eqref{eq:booleanbasic},
$M^{q/p-1}\le\alpha^{(q-p)/(1+(3/4)(p-1))}=\alpha^{1/24}$.
For the second comparison use $1/4$ and $2/3$ in the same way,
with $(p-p_0)/(1+(2/3)(p_0-1))=1/4$. The last comparison is
Lemma~\ref{lem:boolean} on the restricted Boolean function.

\subsection{Sums over the observation times}
For an arbitrary positive integer $N$, $0<t\le\sigma$ and $r\ge1$ put
\[
 F_{N,r}(t)=\frac1a\sum_{j=0}^{N-1}
       \E\big[\one_{\{a_j\le t\}}(a_{j+1}-\sigma)_+^r\big],
 \qquad F_N(t)=F_{N,q}(t).
\]
The process may be observed for as many steps as needed here.
We will prove estimates uniform in $N$ and then use $N=n$.
Convexity of $(x-t)_+$ gives
\begin{equation}\label{eq:flowone}
 \sum_{j=0}^{N-1}\E\big[\one_{\{a_j\le t\}}(a_{j+1}-t)_+\big]
 \le \E(a_N-t)_+-(a-t)_+\le a .
\end{equation}
In fact on $a_j\le t$ the conditional expectation of the summand
equals the conditional Jensen gap, which is nonnegative also on
$a_j>t$. It follows that $F_{N,r}(t)\le1$. Since
$p_0=\frac13q+\frac23$, H\"older's inequality on the sum of the
underlying measures gives
\begin{equation}\label{eq:interpol}
 F_{N,p_0}(t)\le F_N(t)^{1/3}F_{N,1}(t)^{2/3}\le F_N(t)^{1/3}.
\end{equation}

\subsection{A tangent with two shifted arguments}
Put $\beta=2^{1/5}$ and $c_0=1+2^{-10}$. We will compare $\Phi(x)$
with the two summands available in \eqref{eq:flowone} and $F_N(t)$.
For $A>0$ define
\[
 C_A=\tfrac25(1-\eps)-\tfrac35\eps A,\qquad
 D_A=\tfrac35(1-\eps)+\tfrac85\eps A.
\]
\begin{lemma}\label{lem:tangent}
Suppose $0<A\le7/8$, $0<t\le A^2/2^{15}$ and
$\sigma\le A^2/(3\cdot 2^{11})$. If $\beta t\le x\le1$, then
\begin{equation}\label{eq:tangent}
 \Phi(x)\le c_0\left(C_A A^{3/5}(x-t)+
                 D_A A^{-2/5}(x-\sigma)_+^{3/2}\right).
\end{equation}
\end{lemma}
\begin{proof}
Write $z=A^2$. We have $\Phi(x)=xg(\sqrt x)$, where
$g(u)=(1-\eps)u^{3/5}+\eps u^{8/5}$. This function is concave on
$[0,1]$ since $4\eps u\le1-\eps$. Its tangent at $A$ is
$\ell_A(u)=C_A A^{3/5}+D_A A^{-2/5}u$.

For $x\ge z/3$, replacing $x$ by $x-t$ in the first term of
$x\ell_A(\sqrt x)$ and $x^{3/2}$ by $(x-\sigma)^{3/2}$ in the
second preserves at least a factor $(1-2^{-11})^{3/2}>1/c_0$.

For $z/32\le x\le z/3$ the corresponding factor is at least
$(1-2^{-7})^{3/2}$. On $0<u\le A$ the ratio $\ell_A(u)/g(u)$ is
decreasing, since $g'(u)\ge\ell_A'(u)>0$ and $\ell_A(u)\ge g(u)>0$.
It suffices to check at $v=1/\sqrt3$ that
\begin{equation}\label{eq:middle}
 (1-2^{-7})^{3/2}(C_A+D_A v)>
             (1-\eps+\eps Av)v^{3/5}.
\end{equation}
Both sides are affine in $A$ and the inequality holds at $A=0,1$.

For $\beta t\le x\le z/32$ use $\Phi(x)\le x^{13/10}$.
The derivative of $(x/z)^{3/10}/(1-t/x)$ has the sign of
$3x-13t$. The quotient therefore takes its maximum at an endpoint. The two endpoint values are at most
\begin{equation}\label{eq:small}
 \frac{\beta}{\beta-1}(\beta\,2^{-15})^{3/10}
 \quad\text{and}\quad \frac{2^{-3/2}}{1-2^{-10}},
\end{equation}
respectively. Both are smaller than $C_{7/8}\le C_A$, so here
the first term of \eqref{eq:tangent} alone suffices.
\end{proof}

\subsection{Descending through the thresholds}
For each $m$ set
\begin{equation}\label{eq:caps}
 A_m^*=2^{-2-(3+17(m-20))/128},\qquad
 \theta_i=\sigma\beta^{-i},\qquad A_{m,i}=A_m^*\sqrt{\theta_i/\delta_m}
 \quad(1\le i\le 5(m-17)).
\end{equation}
Put
$\theta_0=\sigma$ and $A_{m,0}=1$. The last threshold is $\delta_m$.

\begin{lemma}\label{lem:flow}
For every $N\ge1$ and $m=19,20,21$ one has
$F_N(\delta_m)\le A_m^*$.
\end{lemma}
\begin{proof}
We prove $F_N(\theta_i)\le A_{m,i}$ for all $N$ simultaneously by
induction on $i$. The initial case follows from \eqref{eq:flowone}.
For a step put $t=\theta_i$, $T=\theta_{i-1}=\beta t$, $A=A_{m,i}$ and
$B=A_{m,i-1}$. The following finite comparisons are recorded in
Appendix~\ref{app:checks}. The hypotheses of Lemma~\ref{lem:tangent}
hold, and
\begin{equation}\label{eq:grid}
 t^{1/24}\left(T^{1/4}B^{1/3}
       +c_0 A^{3/5}(1-\eps+\eps A)\right)<A .
\end{equation}

Sum the first inequality in \eqref{eq:three} on the cells with
$\alpha\le t$. If $X\le T$, use the second inequality, bound
$X^{1/4}$ by $T^{1/4}$ and drop the condition on $\alpha$.
Shifting the index to $j+1$ bounds the resulting normalized sum
before the factor $t^{1/24}$ by
$T^{1/4} F_{N+1,p_0}(T)\le T^{1/4}B^{1/3}$, by
\eqref{eq:interpol} and the induction hypothesis.
If $X>T$, bound the clipped moment by the full moment in the
last line of \eqref{eq:three}, then use \eqref{eq:tangent} and
\eqref{eq:flowone}. Together these give
\[
 F_N(t)\le t^{1/24}\left[T^{1/4}B^{1/3}
 +c_0\big(C_A A^{3/5}+D_A A^{-2/5}F_N(t)\big)\right].
\]
The affine function on the right has positive intercept. Its value
at $A$ is less than $A$ by \eqref{eq:grid}, since
$C_A+D_A=1-\eps+\eps A$. Thus its slope is less than one,
and $F_N(t)\le A$. This proves the induction.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:mass}]
For $x>b$, the maximum of $(x-b)/(x-\sigma)^{3/2}$ is attained
at $x=3b-2\sigma$. Therefore
\[
 (x-b)_+\le \Lambda (x-\sigma)_+^{3/2},\qquad
 \Lambda=\frac{2}{3\sqrt{3(b-\sigma)}}.
\]
Whenever $a_j<\delta_m$, the loss is $\E_j(a_{j+1}-b)_+$.
By Lemma~\ref{lem:flow},
$\E(H-H^{(m)})\le\Lambda a F_n(\delta_m)\le\Lambda a A_m^*$.
Using \eqref{eq:total}, we conclude from the scalar comparison
\begin{equation}\label{eq:masscmp}
 1-b-2^{-10}-\Lambda\sum_m\omega_m A_m^*>\frac{1-2^{-5}}3
\end{equation}
that the required mass remains. If $a=0$ the assertion is immediate.
\end{proof}

\section{The energy on a single parent}\label{sec:energy}

The jump sum \eqref{eq:jump} runs over $d$ coordinates. To keep
its bound independent of $d$, we estimate all coordinate changes
at a given state by the entropy of two functions of the next
observation. The exponential in $G$ then supplies the factors needed
to sum over time.

\subsection{Forcing a single hidden sign}
Condition on a cell of $\T_j$. For each $i\in I_j$ let $Z_i$ be
the next independent uniform letter in $\{+,-,*\}$. With
$X=a_{j+1}$ put $V_+=(X-b)_+$ and $V_-=(b-X)_+$. Then
\[
 z=h_j=\min\{\E_j V_+,\E_j V_-\}.
\]
Indeed $\E_j V_+-\E_j V_-=a_j-b$ and
$h_j=\E_j V_+-(a_j-b)_+$. If we make sign $i$ visible with value
$e=\pm1$ in the current state, call the resulting loss $z_i^e$.
It is the same minimum with both expectations conditioned on
$Z_i=e$, since the other letters have unchanged laws. If $z=0$
then every $z_i^e$ is zero.

Suppose $z>0$. For $V$ equal to either $V_+$ or $V_-$ define
\[
 x_{i,e}=\frac{\E_j(V\mid Z_i=e)}{\E_j V}
 \qquad(e=+,-,*).
\]
For each $i$ the three ratios sum to $3$ and
$x_{i,+}+x_{i,-}\ge2$. In fact for fixed other letters the value
of $X$ at $*$ is the average of its values at $+$ and $-$, and both
positive parts are convex. Moreover
\begin{equation}\label{eq:marg}
 \frac13\sum_{i\in I_j}\sum_{e=+,-,*}x_{i,e}\log x_{i,e}
 \le \E_j\left(\frac{V}{\E_j V}\log\frac{V}{\E_j V}\right)
 \le \log\frac{\sup V}{\E_j V}.
\end{equation}
For the first inequality, tilt the uniform product measure by
$V/\E_j V$. Its marginal densities relative to the uniform laws
are the $x_{i,e}$. The difference between the middle and left
expressions is the relative entropy of the tilted law with respect
to the product of its marginals, which is nonnegative by Jensen's
inequality.

\begin{lemma}\label{lem:triple}
If $x,y,c\ge0$, $x+y+c=3$ and $x+y\ge2$, then for every $v>0$,
\begin{align*}
 (x-1)^2+(y-1)^2&\le 2(x\log x+y\log y+c\log c),\\
 (e^{-vx}-e^{-v})^2+(e^{-vy}-e^{-v})^2
 &\le \tfrac12(1-e^{-v})^2(1+e^{-2v})\big((x-1)^2+(y-1)^2\big).
\end{align*}
\end{lemma}
\begin{proof}
Write $x,y=m\pm r$ with $m=1+t$, $0\le t\le1/2$ and
$0\le r\le m$. Expanding $x\log x+y\log y$ about $m$ gives the
lower bound $2m\log m+r^2/m+r^4/(6m^3)$, since all higher even
coefficients are nonnegative. Also
\[
 2(1+t)\log(1+t)+(1-2t)\log(1-2t)\ge 3t^2+t^3 .
\]
For powers $t^j$, $j\ge2$, the coefficients on the left are
$(2^j+2(-1)^j)/(j(j-1))$. Endpoints follow by continuity.
Use
$r^4/(6m^3)-(t/m)r^2\ge-3mt^2/2$
to obtain an entropy sum at least
$t^2+r^2+t^2(1-t)/2\ge t^2+r^2$. This proves the first assertion.

For the second, multiply by $e^{2v}$. On a symmetric pair
$1\pm u$, $0\le u\le1$, the quotient
\[
 \frac{(e^{vu}-1)^2+(1-e^{-vu})^2}{u^2}
\]
is increasing by its even power series. It goes from $2v^2$ to
$(e^v-1)^2(1+e^{-2v})$. If one entry is $1-u$ the other is
$1+s$ with $s\ge u$. By differentiation the increase of
$(1-e^{-vs})^2$ from $u$ to $s$ is at most $v^2(s^2-u^2)$.
This proves the bound for such a pair. If both entries are at
least one, apply $(1-e^{-vs})^2\le v^2 s^2$ separately.
\end{proof}

The ratio $z_i^e/z$ lies between the two ratios $x_{i,e}$ obtained
from $V_+$ and $V_-$. This follows by bounding both conditional
means below by the smaller ratio times $z$, and using the variable
with mean $z$ for the upper bound. By monotonicity of the exponential
the squared change from the value at ratio one is at most the sum
of the two corresponding squared changes. Apply
Lemma~\ref{lem:triple} and \eqref{eq:marg} to each variable.
Using $\sup V_+\le1$, $\sup V_-\le b$ and $v=\rho z$ gives
\begin{equation}\label{eq:sense}
 \sum_{i\in I_j}\frac12\sum_{e=\pm1}
     |e^{-\rho z_i^e}-e^{-\rho z}|^2
 \le\cL(z),\qquad
 \cL(z)=\tfrac32(1-e^{-v})^2(1+e^{-2v})\log\frac b{z^2}.
\end{equation}
Set $\cL(0)=0$.

Changing $r_i$ from $j+1$ to $j$ with sign $e$ changes only $h_j$.
All earlier states coincide and all later states see the same signs.
In the difference of the exponentials we keep the factor from the
earlier losses and bound the factor from later losses by one.
Averaging \eqref{eq:sense}, the event $i\in I_j$ has probability
$3^{-j}$ independently of the other coordinates. On this event
the two possible losses for our comparison are exactly $z$ and
$z_i^e$. This gives
\begin{equation}\label{eq:sensefull}
 \cJ(G)\le\sum_{j=0}^{n-1}
 \E\left[\exp\left(-2\rho\sum_{\ell<j}h_\ell\right)\cL(h_j)\right].
\end{equation}
The $j=n$ term of \eqref{eq:jump} vanishes, and the $j=0$ term
on the right of \eqref{eq:sensefull} only enlarges the bound.

\subsection{Summing the damped losses}
The following one-variable estimate determines the coefficient
of $\cJ(G)$. We give its proof in Appendix~\ref{app:scalar}.

\begin{lemma}\label{lem:scalar}
For $0\le z\le b(1-b)$ and $v=\rho z$,
\begin{equation}\label{eq:scalar}
 \eta\cL(z)+D_0\left((1-b)(1-e^{-2v})+
                         \frac z b e^{-2v}\right)\le 1-e^{-2v}.
\end{equation}
\end{lemma}

\begin{proof}[Proof of Proposition~\ref{prop:energy}]
Fix $m$ and abbreviate $\delta=\delta_m$, $H_*=H^{(m)}$,
$G_*=G^{(m)}$. For $0\le j<n$ put
\[
 z_j=h_j\one_{\{a_j\ge\delta\}},\qquad
 W_j=\exp\left(-2\rho\sum_{\ell<j}z_\ell\right),\qquad
 y_j=1-e^{-2\rho z_j}.
\]
Then $\sum_j W_jy_j=1-e^{-2\rho H_*}=2G_*-G_*^2$.
Expanding $1-W_j$ as the sum of the preceding $W_\ell y_\ell$
and using \eqref{eq:future} gives
\begin{align*}
 \E H_*&=\sum_j\E\left[W_j z_j+W_j y_j\sum_{\ell>j}z_\ell\right]\\
 &\le\sum_j\E\left[W_j\big(b(1-b)y_j+z_j(1-y_j)\big)\right].
\end{align*}
Indeed the conditional expectation of the future sum is at most
$b(1-b)-z_j$. Multiply \eqref{eq:scalar} at $z_j$ by $W_j$ and
sum to obtain
\begin{equation}\label{eq:keptenergy}
 \E G_*^2+\eta\sum_j\E[W_j\cL(z_j)]
       \le 2\E G_*-\frac{D_0}{b}\E H_*.
\end{equation}

There are two errors in going back to the full test $G$. First,
\[
 \E(G^2-G_*^2)\le\rho^2\E(H^2-H_*^2)\le 2\rho^2\delta a .
\]
The first inequality follows by bounding both the sum and the
difference of $G,G_*$ by $\rho$ times the corresponding expressions
for $H,H_*$. For the second, expand the squares and order each pair
of indices, allowing twice the diagonal. If the earlier index $j$
has $a_j<\delta$, the conditional expected sum of all losses from
$j$ onward is at most $\delta$ by \eqref{eq:future}. Otherwise only
later losses at densities below $\delta$ contribute. Stop at the
first such later cell, if any. On each first cell the conditional
expected remaining sum is again at most $\delta$. Multiplying by
$2h_j$ and summing proves the bound, since $\E H\le a$.

Second, the exponential factor in \eqref{eq:sensefull} is at most
$W_j$. Where $a_j<\delta$, we have $h_j\le\delta$, and
\[
 \cL(h_j)\le3\rho^2h_j\delta\log(b/\delta^2)
\]
because $z\log(b/z^2)$ is increasing for $0<z\le\delta$.
Combining the two errors with \eqref{eq:keptenergy} and
\eqref{eq:sensefull} adds at most
$\rho^2\delta a(2+3\eta\log(b/\delta^2))=e_ma/b$.
This proves \eqref{eq:energy}. Finally $k^2/b<448$,
$\log(b/\delta_m^2)<30$ and $\sum_m\omega_m\delta_m=11\cdot2^{-23}$,
so $\sum_m\omega_m e_m<448(2+90\eta)11\cdot 2^{-23}<2^{-8}$.
\end{proof}

\section{Summing the tests over dyadic scales}\label{sec:tensor}

We prove Proposition~\ref{prop:tensor}. Consider a dyadic cube
and the tests from its ancestors restricted to it. A test from a
remote ancestor can still vary substantially on this cube if the
cube is close to the ancestor's midpoint in some coordinate. For
each coordinate there are few such midpoints. Far from a midpoint,
a slice has at most one jump, and we can follow its variance under
bisection. We combine these two facts by allowing a different weight
for each coordinate of each test.

\subsection{A weighted variance bound}
On a product probability space let
$\mathcal V_i(F)=\E_{-i}\Var_i(F)$, where only coordinate $i$ varies
in the inner variance. For a vector $\xi$ of weights define
\[
 \mathcal V_\xi(F)=\Var(F)+\sum_i(\xi_i-1)\mathcal V_i(F).
\]

\begin{lemma}\label{lem:var}
Suppose $F_j$ are finitely many square integrable functions on the
same product, with weights $\xi_{ji}\ge1$ satisfying
$\sum_j\xi_{ji}^{-1}\le K$ for each $i$. Then
\[
 \Var\left(\sum_jF_j\right)\le K\sum_j\mathcal V_{\xi_j}(F_j).
\]
\end{lemma}
\begin{proof}
Reveal the coordinates in order, with martingale differences
$\Delta_i F$. Orthogonality gives
$\sum_i\|\Delta_i F\|_2^2=\Var(F)$ and conditional Jensen gives
$\|\Delta_i F\|_2^2\le\mathcal V_i(F)$. Indeed $\Delta_i F$
is the average over later coordinates of $F-\E_i^{\rm av}F$,
where $\E_i^{\rm av}$ integrates out coordinate $i$ alone.
Apply Cauchy--Schwarz with weights $\xi_{ji}$ to
$\sum_j\Delta_i F_j$ and sum in $i$. Splitting
$\xi_{ji}=1+(\xi_{ji}-1)$ gives the assertion.
\end{proof}

\subsection{Coordinates on a descendant}
Rescale the current cube to $[0,1]^d$. For an ancestor test let
$F$ denote its restriction in these coordinates, $c_i$ the
ancestor midpoint in coordinate $i$ and $r$ its half side length.
At insertion, when the current cube is the parent of the test,
$c_i=r=1/2$. The only possible jump positions along $i$ are
\begin{equation}\label{eq:positions}
 p=c_i\pm r3^{-j},\qquad 1\le j\le n .
\end{equation}
In fact the first nonmiddle digit is constant between these cuts
on either side of the original midpoint. On the central interval
the sign is still hidden at depth $n$, so there is no jump at the
midpoint. The jump amplitude $J_p$ is a function of the other
coordinates only. At insertion its absolute value is
$|G_i(e,j)-G_i(e,j+1)|$ for the sign $e$ of that side. Centering
does not change it.

Index the children by $v\in\{0,1\}^d$ and set
$F^v(x)=F((v+x)/2)$, $Y(v)=\E_x F^v(x)$. Restriction changes
$(c_i,r,p)$ to $(2c_i-v_i,2r,2p-v_i)$, and restricts $J_p$ in
the other coordinates. We can use finite products throughout.
Indeed all cuts at insertion are multiples of $1/N$ for $N=3^n$,
and the same is true after restriction. If $m_i$ is a uniform
label in $\{0,\ldots,N-1\}$ in the child, the parent label is
$\lfloor(Nv_i+m_i)/2\rfloor$. A uniform bit and an independent
uniform label give a uniform parent label. In particular
\begin{equation}\label{eq:totalvariance}
 \E_v Y=\E F,\qquad \Var_v Y+\E_v\Var_x F^v=\Var(F).
\end{equation}

\subsection{Choosing the weights}
Write $\tau=\sqrt2$. In one coordinate call a center $c$ near if
$-8<c<9$ and far otherwise. Start every weight at $1$. In passing
to a child, set the new weight to $1$ if the new center is near,
and to $\tau$ times the old weight otherwise.

In a given coordinate the centers of strict ancestors are distinct
integers outside $(0,1)$. Distinctness follows since the midpoint of
a dyadic interval is an endpoint of each of its two children and
cannot be the midpoint of any strict subinterval in the tree.
At most two of the centers are at distance less than $1$ from
$[0,1]$. On restriction these distances at least double, and there
is at most one new strict ancestor. Thus the numbers at distances
less than $2,4,8$ are at most $3,4,5$, respectively. In particular
there are at most five near strict ancestors.

If the reciprocal weights sum to at most $K$ at a node, they sum
to at most
\[
 1+K/\tau+5(1-1/\tau)=K
\]
at a child, including its own test. Indeed all old reciprocals are
divided by $\tau$ except for at most five that are reset to one.
A near child center has a near predecessor, whose weight was one.
Starting at the root gives the hypothesis of Lemma~\ref{lem:var}
at every node, including nodes where no test is inserted.

\subsection{A scalar estimate for one jump}
For $0\le p\le1$ write $V(p)=p(1-p)$ and $t(p)=\min(p,1-p)$.
For a weight $\xi\ge1$ set
\[
 B_\xi(p)=\big(\xi(2\tau-2)-1\big)V(p)+\xi(2-\tau)/3.
\]
For a center $c$ with its current weight $\xi$, associate to each
cut the coefficient
\[
 \mathcal B(c,\xi,p)=
 \begin{cases}
 0 & p\notin(0,1),\\
 \eta|p-c| & 0<p<1,\ c\text{ near},\\
 B_\xi(p) & 0<p<1,\ c\text{ far}.
 \end{cases}
\]
Let $\xi_e$ be the weight after
restriction by bit $e$.

\begin{lemma}\label{lem:cut}
For $0<p<1$ the coefficient satisfies
\begin{align}
 \mathcal B(c,\xi,p)&\ge(\xi-1)V(p),\label{eq:cutend}\\
 \mathcal B(c,\xi,p)&\ge(\xi-1)t(p)^2+
       \tfrac12\sum_{e=0,1}\mathcal B(2c-e,\xi_e,2p-e).\label{eq:cutstep}
\end{align}
A cut outside $(0,1)$ stays outside in both children.
\end{lemma}
\begin{proof}
At a far center all successors are far. Since $V(p)\le1/4$,
\[
 B_\xi(p)-(\xi-1)V(p)=
 \xi\left((2-\tau)/3-(3-2\tau)V(p)\right)\ge0 .
\]
Let $q=2p$ if $p\le1/2$ and $q=2p-1$ otherwise. At most this
one image is interior. We have
\[
 V(p)-\tfrac12V(q)=t(p)^2,\qquad
 V(p)+\tfrac12V(q)=2t(p)-3t(p)^2\le\tfrac13 .
\]
The choice of $B_\xi$ gives the identity
\[
 B_\xi(p)-(\xi-1)t(p)^2-\tfrac12 B_{\tau\xi}(q)
 =\xi(3-2\tau)\left(\tfrac13-V(p)-\tfrac12 V(q)\right)\ge0.
\]
For $p=1/2$ both images are endpoints and their actual coefficients
vanish, so the same bound suffices.

At a near center $\xi=1$. On a first transition to a far center
$c'$ the new weight is $\tau$, and
\[
 B_\tau(q)=(3-2\tau)q(1-q)+2(\tau-1)/3
       \le \eta(8+t(q))\le\eta|q-c'|.
\]
For the first inequality set $u=t(q)$ and complete the square in
$u$. With $a_0=3-2\tau$ it suffices that
$(a_0-\eta)^2\le4a_0(8\eta-2(\tau-1)/3)$, which follows by
substitution. For a near successor the same distance bound is the
definition. This distance is $2|p-c|$, and at most one child has
an interior cut. Averaging proves \eqref{eq:cutstep}, while
\eqref{eq:cutend} is immediate.
\end{proof}

\subsection{From one coordinate to the whole tree}
For a restricted test $F$ with weights $\xi_i$ define
\[
 \mathcal C(F)=\Var(F)+
     \sum_i\sum_p \mathcal B(c_i,\xi_i,p)\,\E_{-i}J_p^2 ,
\]
with the inner sum over \eqref{eq:positions} in coordinate $i$.
At insertion, \eqref{eq:jump} and the two sides of each midpoint give
\begin{equation}\label{eq:insert}
 \mathcal C(w_U)=\Var_U(G)+\eta\cJ(G)\le\cE_U .
\end{equation}
We claim that at every node,
\begin{equation}\label{eq:cost}
 \mathcal V_\xi(F)\le\mathcal C(F),\qquad
 \mathcal V_\xi(Y)+\E_v\mathcal C(F^v)\le\mathcal C(F).
\end{equation}
Here the child costs use the updated weights. The ordinary variances
in the second inequality agree by \eqref{eq:totalvariance}.

To apply Lemma~\ref{lem:cut}, consider coordinate $i$.
At a far center the interval lies on one side of the center, and
the ratio of the extreme distances is at most $9/8$. Consecutive
distances in \eqref{eq:positions} have ratio $3$. Hence there is at
most one interior cut. If there is none the slice is constant.
If the cut is at $p$, direct computation for a step function gives
\[
 \mathcal V_i(F)=V(p)\E_{-i}J_p^2,\qquad
 \mathcal V_i(Y)\le t(p)^2\E_{-i}J_p^2.
\]
Indeed the averages of a unit step over the two halves differ in
absolute value by $2t(p)$. For fixed other bits the difference for
$Y$ is therefore, up to sign, $2t(p)$ times the average of $J_p$
over the other child intervals. Take the variance of the fair bit
and apply Jensen's inequality. At a near center the coefficient
$\xi_i-1$ is zero, so no such estimates are needed.

For each cut the child coefficient depends only on $v_i$, while
the restricted amplitude depends only on the other coordinates
and their bits. Thus the average child contribution is the average
of the two child coefficients times $\E_{-i}J_p^2$. Multiplying
\eqref{eq:cutend} and \eqref{eq:cutstep} by this second moment
and summing proves \eqref{eq:cost}.

\begin{proof}[Proof of Proposition~\ref{prop:tensor}]
Use the finite dyadic tree down to the deepest parent in $\cP$.
For the list of tests $F_j$ already present at a node, in its own
coordinates, put
\[
 \mathcal S=\left(\sum_j\E F_j\right)^2+
                       K\sum_j\mathcal C(F_j).
\]
At a leaf this bounds $\E(\sum_j F_j)^2$ by Lemma~\ref{lem:var}
and the first part of \eqref{eq:cost}. On restriction the first
term increases in expectation by $\Var_v(\sum_j Y_j)$. By the
same lemma this is at most $K\sum_j\mathcal V_{\xi_j}(Y_j)$,
which is at most the expected decrease in the second term by
\eqref{eq:cost}. Hence the average of the child values of $\mathcal S$
before new insertions is at most the current value.

Inserting a test on $U$ does not change the sum of means, and by
\eqref{eq:insert} increases $\mathcal S$ by at most $K\cE_U$.
Starting with the empty list, multiply the inequalities at each
node by its volume and sum down the tree. The leaf integrals add
to $\|\sum_U w_U\|_2^2$ and the insertions contribute at most
$K\sum_U |U|\cE_U$. This proves \eqref{eq:tensor}.
\end{proof}

All three estimates used in Section~\ref{sec:tests} now follow,
subject only to the scalar and finite comparisons below.

\appendix
\section{The scalar energy inequality}\label{app:scalar}

\begin{proof}[Proof of Lemma~\ref{lem:scalar}]
The assertion is immediate for $z=0$. For $z>0$ put $v=kz/b$,
so $0<v\le3$. Since $D_0(1-b)=3/4$ and $D_0/k=1/4$,
\eqref{eq:scalar} is equivalent to
\[
 \frac{1-(1+v)e^{-2v}}{(1+e^{-2v})(1-e^{-v})^2}
   \ge\frac{15}{64}\log\frac{k^2}{bv^2}.
\]
Using $k^2/b<448$, it suffices to prove
\begin{equation}\label{eq:scalarbounds}
 \frac{1-(1+v)e^{-2v}}{(1+e^{-2v})(1-e^{-v})^2}
 \ge 1+\frac1{2v}-\frac v{24}
 \ge\frac{15}{64}\log\frac{448}{v^2}.
\end{equation}

\emph{The exponential term.}
Put $Q_2(v)=12+6v+v^2$, $Q_3(v)=120+60v+12v^2+v^3$ and
$N_j(v)=Q_j(-v)$. Then
\[
 \frac{N_3(v)}{Q_3(v)}\le e^{-v}\le\frac{N_2(v)}{Q_2(v)} .
\]
Indeed the derivatives of $e^v N_j(v)/Q_j(v)$ for $j=2,3$
are $e^v v^4/Q_2(v)^2$ and $-e^v v^6/Q_3(v)^2$, respectively,
and both functions equal one at zero. The first inequality in
\eqref{eq:scalarbounds} is equivalent to $P(v,e^{-v})\ge0$, where
\[
 P(v,r)=24v(1-(1+v)r^2)-(24v+12-v^2)(1+r^2)(1-r)^2.
\]
This polynomial is concave in $r$ since
$\partial_r^2((1+r^2)(1-r)^2)=12(r-1/2)^2+1$.
It therefore suffices to verify positivity at both rational bounds.

Here is a short coefficient check for the two substitutions.
With $v=3u/(1+u)$ define
\[
 q=(1+u)^jQ_j(v),\qquad h=(1+u)^jN_j(v),\qquad
 D_j(u)=(1+u)^2 q^4 P(v,h/q).
\]
Expanding gives
\[
 D_j=72u\big((1+u)q^2-(1+4u)h^2\big)q^2
      -(12+96u+75u^2)(q^2+h^2)(q-h)^2 .
\]
For $j=2,3$ the coefficients below degree four vanish, and
\[
 [u^s]D_j\ge\tfrac14[u^4]D_j>0
                \quad(4\le s\le4j+2).
\]
For example, the two input polynomials can be generated as
\[
 \sum_{\ell=0}^j \big([v^\ell]Q_j(v)\big)
                  (\pm3u)^\ell(1+u)^{j-\ell},
\]
with the positive sign for $q$ and the negative sign for $h$.
The coefficient bounds use only integer arithmetic.
This proves the claim for $0\le v<3$ and the endpoint follows
by continuity.

\emph{The logarithm.}
If $2^m r a^2=448$ with $r,a>0$, then
\[
 v\log(448/v^2)\le v(m\log2+r-1)+2(a-v),
\]
by applying $\log x\le x-1$ to $r$ and $a/v$.
Use $(m,r,a)=(9,7/8,1)$ on $0<v\le5/4$ and
$(8,7/9,3/2)$ on $5/4\le v\le3$. The exponential series
through degree four gives $\log2<25/36$. On each interval,
\[
 24v+12-v^2-\frac{45}{8}
       \left[v\left(\frac{25m}{36}+r-1\right)+2(a-v)\right]
\]
is concave and is at least $1/8$ at both endpoints, including
the limit at zero. This proves the second inequality in
\eqref{eq:scalarbounds}.
\end{proof}

\section{Finite comparisons}\label{app:checks}

We give the interval rules and all the ranges of the finite checks.
In particular, the comparisons in the two continuous parameters of
Lemma~\ref{lem:boolean} follow from bounds on whole intervals.

\subsection{Enclosing powers}
Set $M=2^{48}$. For $x=a/b\ge0$ rational and integers $m\ge0$,
$n\ge1$, take the largest nonnegative integer $l$ satisfying
\[
 l^n b^m\le M^n a^m.
\]
Then $x^{m/n}\in[l/M,(l+1)/M]$. This requires only integer
powers and binary search. One may retain exact values for integer
powers and use reciprocals for negative exponents. For an interval
of nonnegative inputs take the lower and upper bounds at its two
ends. Use rational interval addition and subtraction, the minimum
and maximum of the four endpoint products at multiplication, and
reciprocals of strictly positive intervals for division. Write
$\operatorname{hull}$ for the smallest interval containing its
arguments.

\subsection{The eleven endpoint choices}
The function $V_r$ in \eqref{eq:residual} extends to
$V_r(0)=r(r-1)/2$. It decreases for $0\le r\le1$ and increases
for $1\le r\le2$ as $h$ runs from zero to one. Indeed for $h<1$,
\[
 V_r(h)=\sum_{j\ge1}\binom r{2j}h^{2j-2},
\]
and the coefficients have the asserted signs. Use continuity at
$h=1$. Also $0\le F_\gamma\le1$. For $0\le t\le1$ we have
$(4/9)(1-t)\le 1-t^{4/9}\le1-t$, by concavity and
$t^{4/9}\ge t$. Thus
\[
 -\tfrac49 V_\gamma\le J_\gamma\le -V_\gamma
 \qquad(0<h\le1).
\]
These comparisons avoid division by a small interval containing
zero.

For each interval in \eqref{eq:breaks}, retain its $\gamma$ and
take both endpoints $x$, omitting $x=0$. Put
$h_j=1-(1-j/32)^3$ for $0\le j\le32$. On each interval
$[l,r]=[h_j,h_{j+1}]$ form the following enclosures for all the
exponents $s$ used in \eqref{eq:residual},
\begin{align*}
 \boldsymbol V_s&=\operatorname{hull}(V_s(l),V_s(r)),\\
 \boldsymbol F_s&=1+[l^2,r^2]\boldsymbol V_s,\\
 \boldsymbol J_\gamma&=\operatorname{hull}
       (-\tfrac49\boldsymbol V_\gamma,-\boldsymbol V_\gamma).
\end{align*}
The values at the two endpoints in the first line are computed
with the power rule above, using the exact extension at zero.
If $i=10\gamma$, the six exponents $s$ multiplied by $90$ are
\[
 117,\quad162,\quad117-4i,\quad162-4i,\quad130-4i,\quad9i .
\]
Enclose $\eps=\sqrt{2^{-9}}$, $y=x^{13/90}$ and $z=\eps\sqrt x$.
Substitute the resulting intervals directly into \eqref{eq:residual},
keeping the brackets as written. The upper endpoint is less than
$-2^{-14}$ in all $11\cdot32=352$ cases. The case $h=0$ in
\eqref{eq:momentcmp} is equality before division.

\subsection{The grid and the remaining powers}
For each $m=19,20,21$ and $1\le i\le5(m-17)$ take $t,T,A,B$
as in the proof of Lemma~\ref{lem:flow}. One can evaluate the
numbers in \eqref{eq:caps} directly as
\[
 \theta_i=2^{-(85+i)/5},\qquad
 A_{m,i}=2^{-[5(1007-47m)+64i]/640}\quad(i>0),
 \qquad A_{m,0}=1.
\]
For each of the $10+15+20=45$ steps the same interval rules give
\[
 A\le7/8,\qquad 2^{15}t\le A^2,\qquad
 3\cdot2^{11}\sigma\le A^2
\]
and an upper endpoint for the left side of \eqref{eq:grid}
strictly below the lower endpoint of $A$. For the tangent estimate
one checks $c_0(1-2^{-11})^{3/2}>1$, \eqref{eq:middle} at $A=0,1$,
and each expression in \eqref{eq:small} against $C_{7/8}$.
Direct interval substitution also gives \eqref{eq:masscmp},
$k^2/b<448$, \eqref{eq:budget} and \eqref{eq:trial}.

\subsection{Reproducing the computations}
The source archive includes \texttt{check.py} alongside
\texttt{main.tex}. Run \texttt{python3 -B check.py} with Python~3.10
or later to reproduce the interval comparisons and the two polynomial
expansions in Appendix~\ref{app:scalar}. The script uses only the
standard library and requires no data files. The following table gives the inputs for its two
loops. For \eqref{eq:residual}, each pair $(10\gamma,-\log_2 x)$
uses both endpoints of every one of the $32$ intervals in $h$.
\smallskip
\begin{center}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{c@{\qquad}l@{\qquad}r}
\hline
Comparison & Parameters & Cases\\
\hline
\eqref{eq:residual} & $(10\gamma,-\log_2 x)=(9,9),(8,9),(8,5),(7,5),(7,3)$ & $160$\\
 & \phantom{$(10\gamma,-\log_2 x)={}$}$(6,3),(6,2),(5,2),(5,1),(0,1),(0,0)$ & $192$\\
\eqref{eq:grid} & $m=19,20,21$ and $1\le i\le5(m-17)$ & $45$\\
\hline
\end{tabular}
\end{center}
\smallskip
The monotonicity in $h$ of the individual divided differences
extends the bounds from endpoints to closed intervals. Convexity
in $y$ then covers all densities between the breakpoints.

\section{The formal statement and proof in Lean}\label{app:lean}
The Lean~4 formalization of Theorem~\ref{thm:main} is available at
\begin{center}
 \url{https://github.com/alizeisnotalice/john-nirenberg-lean}.
\end{center}
The links to the proof files below use
\href{\repo/tree/\rev}{commit \texttt{4f973a7be52b}}.
The file
\href{\repo/blob/\rev/JohnNirenbergStatement/Challenge.lean}{\texttt{Challenge.lean}}
defines the cube as a product of closed intervals of common radius
and takes the supremum over all contained cubes of positive radius.
It imports only Mathlib and uses its Lebesgue measure and integral
directly, so the statement can be read independently of the proof.
In \href{\repo/blob/\rev/JohnNirenbergStatement/Solution.lean}{\texttt{Solution.lean}},
the declaration \texttt{seminorm\_eq} identifies this supremum
with the one in the proof library. The theorem
\texttt{JohnNirenbergStatement.explicit\_bound} gives
\eqref{eq:main}, and \texttt{JohnNirenbergStatement.answer}
quantifies the constants before the dimension.

The modules \module{MomentCheck} and \module{GridCheck} give
the real inequalities certified by the integer witnesses in
\href{\repo/tree/\rev/JohnNirenberg/Rows}{\texttt{Rows}}.
Lean checks the witnesses with \texttt{decide +kernel}.
The kernel uses the witnesses directly and runs no Python code.
The formalization uses the same estimates with some differences
in the proofs of scalar inequalities. For instance, \module{ScalarRatio} proves
positivity at the two rational bounds in Appendix~\ref{app:scalar}
by decomposing polynomials into nonnegative terms.

\Needspace{14\baselineskip}
\subsection{Proof map and verification}
The table links the main estimates to their Lean modules.
A diagram of the dependencies among the lemmas is available at
\begin{center}
 \url{https://alizeisnotalice.github.io/john-nirenberg-lean/blueprint/}.
\end{center}
\smallskip
\begin{center}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}ll@{}}
\hline
Result & Lean modules\\
\hline
Boolean moment bound (Lemma~\ref{lem:boolean}) & \module{BooleanMoment}, \module{MeshProof}\\
Retained mass (Proposition~\ref{prop:mass}) & \module{Loss}, \module{Mass}\\
Parent energy (Proposition~\ref{prop:energy}) & \module{Sensitivity}, \module{ParentEnergy}\\
Summation (Proposition~\ref{prop:tensor}) & \module{RowCost}, \module{TreeEstimate}\\
Packing (Proposition~\ref{prop:pack}) & \module{ParentBounds}, \module{Packing}\\
First crossings and decay & \module{FirstCrossing}, \module{Decay}\\
\hline
\end{tabular}
\end{center}

\smallskip
The project pins Lean~4.36.0 and
\href{https://github.com/leanprover-community/mathlib4/commit/fc4f59e577feb1a4956671bc04ac18aaaf8cd842}{Mathlib revision \texttt{fc4f59e577fe}}.
From the root of the John--Nirenberg repository, the following
commands build the project and replay the solution and its imports
in a fresh kernel environment.
\begin{verbatim}
lake exe cache get
lake build
lake env leanchecker --fresh JohnNirenbergStatement.Solution
\end{verbatim}
The build checks that both final declarations depend only on
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\section*{Use of generative AI}
OpenAI Codex assisted in developing the mathematical arguments,
implementing the Lean formalization, generating the integer
witnesses, and drafting and typesetting this manuscript.

\Needspace{5\baselineskip}
\bigskip
\noindent
\begingroup
\footnotesize
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}l@{\qquad}l@{}}
\textsc{Yibo Peng} & \href{mailto:3855410249@qq.com}{\nolinkurl{3855410249@qq.com}} \\
\textsc{Haotian Tang} & \href{mailto:77552828@qq.com}{\nolinkurl{77552828@qq.com}} \\
\textsc{Zhihao Zheng} & \href{mailto:guanerzhishuigao@gmail.com}{\nolinkurl{guanerzhishuigao@gmail.com}}
\end{tabular}
\endgroup
\par

\begin{thebibliography}{9}

\bibitem{BDG}
A.~Burchard, G.~Dafni and R.~Gibara,
\href{https://doi.org/10.1090/tran/8629}{\emph{Mean oscillation bounds on rearrangements}},
Trans. Amer. Math. Soc. \textbf{375} (2022), no.~6, 4429--4444.

\bibitem{Cwikel}
M.~Cwikel,
\href{https://doi.org/10.1016/j.indag.2020.02.006}{\emph{Unions of cubes in $\mathbb R^n$, combinatorics in $\mathbb Z^n$ and the John--Nirenberg and John--Str\"omberg inequalities}},
Indag. Math. (N.S.) \textbf{31} (2020), no.~5, 767--790.
See also \href{https://arxiv.org/pdf/1702.00602\#page=2}{arXiv:1702.00602, p.~2}.

\bibitem{CSS}
M.~Cwikel, Y.~Sagher and P.~Shvartsman,
\href{https://doi.org/10.1016/j.jfa.2012.04.003}{\emph{A new look at the John--Nirenberg and John--Str\"omberg theorems for BMO}},
J. Funct. Anal. \textbf{263} (2012), no.~1, 129--166.

\bibitem{JN}
F.~John and L.~Nirenberg,
\href{https://doi.org/10.1002/cpa.3160140317}{\emph{On functions of bounded mean oscillation}},
Comm. Pure Appl. Math. \textbf{14} (1961), no.~3, 415--426.

\bibitem{Wik}
I.~Wik,
\href{https://doi.org/10.1007/BF02387375}{\emph{On John and Nirenberg's theorem}},
Ark. Mat. \textbf{28} (1990), no.~1, 193--200.

\end{thebibliography}
\end{document}